\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Triangular triples with a prescribed term: maximal order and the
Erd\H{o}s--Selfridge conjecture for two consecutive integers}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\
\small ORCID 0009-0009-1526-1178}
\date{26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $T_n=n(n+1)/2$ and let $R(a)$ be the number of pairs $(b,c)$ of positive
integers with $T_a+T_b=T_c$. It is known that $R(a)+1$ is the number $F(a)$ of
odd divisors of $a(a+1)$. We study
$\alpha=\limsup_{a\to\infty}\log F(a)\,\log\log a/\log a$. We prove
$\log 2\le\alpha\le 2\log 2$ and, more precisely,
$\lambda\log 2\le\alpha\le\lambda\log\frac43+2\log\frac32$, where
$\lambda=\limsup_{n\to\infty}(\omega(n)+\omega(n+1))\log\log n/\log n$ is the
quantity of the Erd\H{o}s--Selfridge conjecture ($\lambda=1$) for two
consecutive integers. Hence $\alpha=2\log 2$ if and only if $\lambda=2$, and
$\lambda=1$ implies $\alpha\le\log 3$. We also show that, when
$\omega(a)+\omega(a+1)$ is close to $\log a/\log\log a$, any value of $F(a)$
beyond $2^{\log a/\log\log a}$ forces $a(a+1)$ to have a large powerful part,
and that such $a$ are rare. The value of $\alpha$ remains open.
\end{abstract}

\section{Introduction and statements}

Throughout, $p$ denotes a prime, $\omega(n)$ the number of distinct prime
factors of $n$, $\tau(n)$ the number of positive divisors of $n$, and $o(n)$
the odd part of $n$ (the largest odd divisor of $n$). For $a\ge 1$ put
\[
T_a=\frac{a(a+1)}2,\qquad
R(a)=\#\{(b,c)\in\mathbb{Z}_{\ge1}^2:\ T_a+T_b=T_c\},\qquad
F(a)=\tau\bigl(o(a)\bigr)\,\tau\bigl(o(a+1)\bigr).
\]
Since $\gcd(a,a+1)=1$, $F(a)=\tau(o(a(a+1)))$ is the number of odd divisors of
$a(a+1)$.

\begin{proposition}[Nyblom \cite{Ny}; see also \cite{TC}, \cite{OEIS}
A309507]\label{prop:id}
For every $a\ge1$, $R(a)=F(a)-1$.
\end{proposition}

We include the short proof in Section~\ref{sec:id} for completeness. The
object of this note is the maximal order of $F$. Define
\[
\alpha=\limsup_{a\to\infty}\frac{\log F(a)\,\log\log a}{\log a},
\qquad
\lambda=\limsup_{n\to\infty}\frac{(\omega(n)+\omega(n+1))\,\log\log n}{\log n}.
\]
The quantity $\lambda$ was considered by Erd\H{o}s and Selfridge \cite{ES},
who suggested the conjecture that, for every fixed number $k$ of consecutive
integers, the corresponding upper limit equals $1$; this is part of
Erd\H{o}s Problem \#890 \cite{EP890}, listed there as open, and $\lambda$ is
the case $k=2$. Erd\H{o}s and Nicolas \cite[\S 3.4]{EN} return to the same
upper limit, and Luca and Pollack \cite{LP} note that improving the trivial
upper bound $2$ for $\omega(n(n+1))$ appears out of reach. The bounds
$1\le\lambda\le 2$ are elementary: by the prime number theorem
$\omega(N)\le(1+o(1))\log N/\log\log N$ (see \cite[Chapter XXII]{HW}), which
applied to $N=n(n+1)$ gives $\lambda\le2$, and $\lambda\ge1$ follows from the
construction in the proof of Theorem~\ref{thm:uncond} below.

\begin{theorem}\label{thm:uncond}
$\log 2\le\alpha\le 2\log 2$.
\end{theorem}

\begin{theorem}\label{thm:lambda}
$\displaystyle \lambda\log 2\ \le\ \alpha\ \le\ \lambda\log\tfrac43+2\log\tfrac32
\;=\;(2\lambda-2)\log 2+(2-\lambda)\log 3.$
\end{theorem}

\begin{corollary}\label{cor:equiv}
\begin{enumerate}
\item[(a)] $\alpha=2\log 2$ if and only if $\lambda=2$.
\item[(b)] If $\lambda=1$, then $\log 2\le\alpha\le\log 3$.
\item[(c)] If $\alpha=\log 2$, then $\lambda=1$.
\end{enumerate}
\end{corollary}

For $n\ge1$ let $Q(n)=\prod_{p^e\,\|\,n,\ e\ge 2}p^e$ be the powerful part
of $n$.

\begin{theorem}\label{thm:powerful}
Let $\varepsilon\ge0$ and $\eta>\varepsilon\log2$ be fixed, and put
$c=(\eta-\varepsilon\log 2)/\log\frac32$. For every $c'<c$ there is
$a_0=a_0(\varepsilon,\eta,c')$ such that every integer $a\ge a_0$ with
\[
\omega(a)+\omega(a+1)\le(1+\varepsilon)\frac{\log a}{\log\log a}
\quad\text{and}\quad
\log F(a)\ge(\log 2+\eta)\frac{\log a}{\log\log a}
\]
satisfies $Q(a)\,Q(a+1)\ge a^{c'}$.
\end{theorem}

\begin{proposition}\label{prop:count}
For every fixed $c\in(0,2]$ and all $X\ge 2$,
\[
\#\{a\le X:\ Q(a)\,Q(a+1)\ge a^{c}\}\ \ll_c\ X^{1-c/8}.
\]
\end{proposition}

\begin{proposition}\label{prop:rare}
For every fixed $\delta\in(0,1)$, as $X\to\infty$,
\[
\#\Bigl\{a\le X:\ \omega(a)+\omega(a+1)\ge(1+\delta)\frac{\log X}{\log\log X}\Bigr\}
\ \le\ X^{1-\delta+o(1)}.
\]
\end{proposition}

Proposition~\ref{prop:rare} is a direct consequence of the classical upper
bound for the number of integers with many prime factors (compare
\cite{EN}); we give a self-contained proof. Thus integers $a$ that would
witness $\lambda>1$ are rare, and by Theorem~\ref{thm:powerful} and
Proposition~\ref{prop:count} so are the integers $a$ with
$\omega(a)+\omega(a+1)\le(1+o(1))\log a/\log\log a$ and
$\log F(a)\ge(\log 2+\eta)\log a/\log\log a$. Neither statement excludes such
integers.

\paragraph{Status.} All statements labelled Theorem, Proposition, Lemma or
Corollary are proved here in full, with the prime number theorem \cite{HW},
\cite{ESz} and Mertens' estimate. Proposition~\ref{prop:id} is known. We did
not find Theorems~\ref{thm:uncond}, \ref{thm:lambda}, \ref{thm:powerful} and
Corollary~\ref{cor:equiv} in the literature (searches in arXiv, zbMATH, the
OEIS, erdosproblems.com and public repositories; not exhaustive); the
arguments are elementary and novelty is not established. The value of
$\alpha$ and the value of $\lambda$ remain open. Nothing in this note has been
checked by a third party.

\section{Proof of Proposition \ref{prop:id}}\label{sec:id}

For integers $b\ge0$, $c\ge 0$, the equation $T_a+T_b=T_c$ is equivalent to
$(c-b)(c+b+1)=a(a+1)$. Put $u=c-b$, $v=c+b+1$. Then $u+v=2c+1$ is odd,
$v-u=2b+1\ge1$, and $uv=a(a+1)$. Conversely, let $u<v$ be positive integers
of opposite parity with $uv=a(a+1)$; then $b=(v-u-1)/2\ge0$ and
$c=(u+v-1)/2\ge b$ are integers with $T_a+T_b=T_c$. So solutions $(b,c)$ with
$b\ge0$ correspond bijectively to unordered factorizations
$a(a+1)=uv$ into factors of opposite parity ($u\ne v$ is automatic). In such
a factorization exactly one factor is odd, the odd factor $d$ can be any odd
divisor of $a(a+1)$, and it determines the factorization. Hence there are
$\tau(o(a(a+1)))=F(a)$ solutions with $b\ge0$. Exactly one of them has $b=0$,
namely $c=a$ (that is, $\{u,v\}=\{a,a+1\}$). \qed

\section{Proofs of Theorems \ref{thm:uncond} and \ref{thm:lambda}}

\begin{lemma}\label{lem:exp}
For every integer $e\ge1$, $\ \log(e+1)\le\log 2+(e-1)\log\frac32$.
\end{lemma}
\begin{proof}
Equality holds for $e=1$. For $e\ge1$,
$\log(e+2)-\log(e+1)=\log\bigl(1+\frac1{e+1}\bigr)\le\log\frac32$, and the
claim follows by induction.
\end{proof}

\begin{lemma}\label{lem:main}
Let $a\ge 16$, $L=\log a$, $\ell=\log\log a$, $N=a(a+1)$, $y=L/\ell^{3}$,
and write $N=\prod_p p^{e_p}$. Let
\[
K=\#\{p>y:\ p\mid N\},\qquad E=\sum_{p>y}e_p .
\]
Then, with absolute implied constants,
\begin{align}
\log\tau(N)&\le K\log2+(E-K)\log\tfrac32+O\!\left(\frac{L}{\ell^{2}}\right),
\label{eq:tau}\\
E&\le\frac{2L+1}{\ell-3\log\ell}\quad\text{whenever }\ell>3\log\ell ,
\label{eq:E}\\
\log\bigl(Q(a)Q(a+1)\bigr)&\ge(E-K)\,(\ell-3\log\ell).\label{eq:Q}
\end{align}
\end{lemma}
\begin{proof}
We have $N\le 2a^2$, so $\log N\le 2L+1$. For every $p$,
$e_p\le\log N/\log 2\le 3L+2$. The number of primes $p\le y$ is at most $y$,
hence
\[
\sum_{p\le y}\log(e_p+1)\le y\log(3L+3)=O\!\left(\frac{L\log L}{\ell^{3}}\right)
=O\!\left(\frac{L}{\ell^{2}}\right),
\]
because $\log L=\ell$. For the primes $p>y$ dividing $N$ we have $e_p\ge1$,
and Lemma~\ref{lem:exp} gives
$\sum_{p>y,\,p\mid N}\log(e_p+1)\le K\log2+(E-K)\log\frac32$. This proves
\eqref{eq:tau}. Next, $p>y$ implies $\log p>\log y=\ell-3\log\ell$, so
$E(\ell-3\log\ell)\le\sum_p e_p\log p=\log N\le 2L+1$, which is \eqref{eq:E}.
Finally, since $\gcd(a,a+1)=1$ we have $Q(a)Q(a+1)=Q(N)$, and
\[
\log Q(N)\ \ge\sum_{p>y,\ e_p\ge2}e_p\log p\ \ge\sum_{p>y,\ p\mid N}(e_p-1)\log p
\ \ge\ (E-K)(\ell-3\log\ell).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:lambda}]
\emph{Upper bound.} Fix $\varepsilon>0$. By definition of $\lambda$, for all
large $a$ we have $K\le\omega(N)=\omega(a)+\omega(a+1)\le(\lambda+\varepsilon)L/\ell$.
Writing the right-hand side of \eqref{eq:tau} as
$K\log\frac43+E\log\frac32+O(L/\ell^2)$, and using \eqref{eq:E} in the form
$E\le(2+o(1))L/\ell$, we get
\[
\log F(a)\le\log\tau(N)\le\Bigl((\lambda+\varepsilon)\log\tfrac43+2\log\tfrac32+o(1)\Bigr)\frac{L}{\ell}.
\]
Hence $\alpha\le(\lambda+\varepsilon)\log\frac43+2\log\frac32$ for every
$\varepsilon>0$. The identity
$\lambda\log\frac43+2\log\frac32=(2\lambda-2)\log2+(2-\lambda)\log3$ is
immediate.

\emph{Lower bound.} For every $n\ge1$ the integer $n(n+1)$ is even, so
$o(n(n+1))$ has exactly $\omega(n)+\omega(n+1)-1$ distinct prime factors, and
$F(n)\ge 2^{\omega(n)+\omega(n+1)-1}$. Taking $n$ along a sequence realizing
the upper limit $\lambda$ gives $\alpha\ge\lambda\log 2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:uncond}]
The upper bound follows from Theorem~\ref{thm:lambda} and $\lambda\le2$. For
the lower bound, let $k\ge2$, let $q_1=3<q_2<\dots<q_k$ be the first $k$ odd
primes, $M=q_2\cdots q_k$ and $P=3M$. By the Chinese remainder theorem there
is a unique $a\in[1,P]$ with $a\equiv0\pmod 3$ and $a\equiv-1\pmod M$. Since
$P\not\equiv-1\pmod{q_2}$, we have $a<P$; since $M\mid a+1$, we have
$a\ge M-1=P/3-1$. Moreover $3\mid o(a)$ and $M\mid o(a+1)$, so
$F(a)\ge 2\cdot2^{k-1}=2^k$ and $\omega(a)+\omega(a+1)\ge k$. By the prime
number theorem $\log P\sim k\log k$, hence $k\sim\log P/\log\log P$, and
$\log a=\log P+O(1)$. Therefore, as $k\to\infty$,
\[
\log F(a)\ \ge\ k\log2=(\log2+o(1))\frac{\log a}{\log\log a},
\qquad
\omega(a)+\omega(a+1)\ \ge\ (1+o(1))\frac{\log a}{\log\log a}.
\]
This gives $\alpha\ge\log 2$ and $\lambda\ge1$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:equiv}]
(a) If $\lambda=2$ then $\alpha\ge2\log2$ by the lower bound of
Theorem~\ref{thm:lambda}, and $\alpha\le 2\log 2$ by
Theorem~\ref{thm:uncond}. If $\lambda<2$, the upper bound of
Theorem~\ref{thm:lambda} reads
$\alpha\le2\log2-(2-\lambda)\log\frac43<2\log2$.
(b) Put $\lambda=1$ in Theorem~\ref{thm:lambda} and use
Theorem~\ref{thm:uncond}.
(c) If $\alpha=\log2$ then $\lambda\le1$ by the lower bound of
Theorem~\ref{thm:lambda}, and $\lambda\ge1$.
\end{proof}

\section{Proofs of Theorem \ref{thm:powerful} and Propositions \ref{prop:count}, \ref{prop:rare}}

\begin{proof}[Proof of Theorem \ref{thm:powerful}]
Let $a$ satisfy the two hypotheses, with the notation of
Lemma~\ref{lem:main}. Then $K\le\omega(N)\le(1+\varepsilon)L/\ell$, and
\eqref{eq:tau} together with $F(a)\le\tau(N)$ gives
\[
(\log2+\eta)\frac L\ell\le(1+\varepsilon)\log2\,\frac L\ell+(E-K)\log\tfrac32+O\!\left(\frac{L}{\ell^2}\right),
\]
that is, $(E-K)\log\frac32\ge(\eta-\varepsilon\log2)L/\ell-O(L/\ell^2)$. By
\eqref{eq:Q},
\[
\log\bigl(Q(a)Q(a+1)\bigr)\ \ge\ \Bigl(c-O\bigl(\tfrac1\ell\bigr)\Bigr)\frac{L}{\ell}\,(\ell-3\log\ell)
=\bigl(c-o(1)\bigr)L ,
\]
where the $o(1)$ depends only on $a$, $\varepsilon$ and $\eta$ and tends to
$0$ as $a\to\infty$. This is at least $c'L$ for $a\ge a_0(\varepsilon,\eta,c')$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:count}]
The integers $a\le\sqrt X$ contribute at most $\sqrt X\le X^{1-c/8}$, since
$c\le2$. Let $\sqrt X<a\le X$ with $Q(a)Q(a+1)\ge a^c$. Then
$Q(a)Q(a+1)>X^{c/2}$, so some $n\in\{a,a+1\}$ has $Q(n)>W:=X^{c/4}$. Every
$n$ is divisible by its powerful part, so
\[
\#\{n\le X+1:\ Q(n)>W\}\le\sum_{\substack{q\ \mathrm{powerful}\\ q>W}}\frac{X+1}{q}
\ \ll\ \frac{X}{\sqrt W},
\]
where we used that the number of powerful integers up to $t$ is $O(\sqrt t)$
\cite{ESz} and partial summation. Each such $n$ accounts for at most two
values of $a$. The bound $X\,W^{-1/2}=X^{1-c/8}$ follows.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:rare}]
Put $L=\log X$, $\ell=\log\log X$, $k=\lceil(1+\delta)L/\ell\rceil$ and
$x=2X^2$. The map $a\mapsto a(a+1)$ is injective, $a(a+1)\le x$ for $a\le X$,
and $\omega(a(a+1))=\omega(a)+\omega(a+1)$. So it suffices to bound the number
of $M\le x$ with $\omega(M)\ge k$. Such an $M$ is divisible by a squarefree
$d$ with exactly $k$ prime factors, and the number of multiples of $d$ up to
$x$ is at most $x/d$. Expanding the $k$-th power, in which each such $d$
occurs $k!$ times,
\[
\#\{M\le x:\ \omega(M)\ge k\}\ \le\ x\sum_{\substack{d\le x\ \mathrm{squarefree}\\ \omega(d)=k}}\frac1d
\ \le\ \frac{x}{k!}\Bigl(\sum_{p\le x}\frac1p\Bigr)^{k}
\ \le\ x\Bigl(\frac{e\,(\log\log x+1)}{k}\Bigr)^{k},
\]
by Mertens' estimate $\sum_{p\le x}1/p\le\log\log x+1$ for $x\ge3$ and
$k!\ge(k/e)^k$. Now $\log\log x=\ell+O(1)$ and $\log k=\ell-\log\ell+O(1)$,
so the logarithm of the right-hand side is
\[
2L+O(1)+k\bigl(\log\ell-\ell+\log\ell+O(1)\bigr)
=2L-(1+\delta)L+O\!\left(\frac{L\log\ell}{\ell}\right)=(1-\delta+o(1))L .
\qedhere
\]
\end{proof}

\section{Remarks}

\begin{remark}[Prime powers imposed by congruences]\label{rem:crt}
Let $\mathcal P$ be a finite set of odd primes with exponents $e_p\ge1$, such
that $M=\prod_{p\in\mathcal P}p^{e_p}\le X$, and let $a\le M$ be any integer
with $p^{e_p}\mid a(a+1)$ for all $p\in\mathcal P$. The divisibility
conditions guarantee only $F(a)\ge G:=\prod_{p\in\mathcal P}(e_p+1)$, and
$\log G\le(\log2+o(1))\log X/\log\log X$ as $X\to\infty$. Indeed, with
$L=\log X$, $\ell=\log\log X$ and $y=L/\ell^3$, the primes $p\le y$ contribute
at most $y\log(2L+1)=O(L/\ell^2)$ to $\log G$, and for $p>y$ we use
$\log(e+1)\le e\log 2$ and
$\sum_{p>y}e_p\,(\ell-3\log\ell)\le\log M\le L$. So the lower bound
$\alpha\ge\log2$ of Theorem~\ref{thm:uncond} is the best that can be
guaranteed in this way.
\end{remark}

\begin{remark}[The gap between $\log 2$ and $\log 3$]
Suppose $\lambda=1$ and $\alpha>\log 2$. Put $\eta=(\alpha-\log2)/2$ and
choose $\varepsilon>0$ with $\varepsilon\log2<\eta$. Infinitely many $a$
satisfy both hypotheses of Theorem~\ref{thm:powerful}, so there is $c'>0$
with $Q(a)Q(a+1)\ge a^{c'}$ for infinitely many $a$; by
Proposition~\ref{prop:count} such $a$ have density zero. We do not know how
to exclude them. The upper bound $\log 3$ in Corollary~\ref{cor:equiv}(b)
corresponds to the extreme case in which almost all of $a(a+1)$ is powerful.
\end{remark}

\begin{remark}[Computations]
The ancillary script \texttt{anc/verify\_triangular\_F.py} (plain Python with
numpy) checks Proposition~\ref{prop:id} by brute force for $a\le60$, the
integer form $(e+1)2^{e-1}\le2\cdot3^{e-1}$ of Lemma~\ref{lem:exp} for
$e\le2000$, the construction in the proof of Theorem~\ref{thm:uncond} for
$2\le k\le14$, and lists the record values of $F(a)$ for $a\le2\cdot10^6$.
The last records are $F(488565)=1024$, $F(812174)=1152$, $F(1319625)=1536$
and $F(1413125)=1600$. At this size the ratio
$\log F(a)\log\log a/\log a$ is about $1.38$; this range is far from the
asymptotic regime (for comparison, $\tau(963761198400)=6720$ gives the ratio
$\log\tau(n)\log\log n/\log n\approx1.06$, while the upper limit of that ratio
is $\log 2\approx0.693$), and the computation gives no information on the
value of $\alpha$. Record values of
$\tau(T_n)$ are tabulated in \cite{OEIS} (A076711, A101755, A101756).
\end{remark}

\end{document}